\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\modu}{mod}
\newcommand{\Nzero}{\mathbb N_0}

\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\im}{im}
\newcommand{\freealg}{k\langle x,y\rangle}

\makeatletter
\let\MainAddContentsLine\addcontentsline
\let\MainBibliography\thebibliography
\newcommand{\PartContents}[1]{%
  \setcounter{section}{0}%
  \setcounter{equation}{0}%
  \setcounter{theorem}{0}%
  \section*{Contents}%
  \@starttoc{#1}%
  \renewcommand{\addcontentsline}[3]{%
    \def\ContentsTarget{##1}\def\MainContentsTarget{toc}%
    \ifx\ContentsTarget\MainContentsTarget
      \MainAddContentsLine{#1}{##2}{##3}%
    \else
      \MainAddContentsLine{##1}{##2}{##3}%
    \fi}%
  \renewcommand{\thebibliography}[1]{%
    \MainBibliography{##1}%
    \phantomsection
    \addcontentsline{toc}{section}{\refname}}%
}
\makeatother

\let\MainLabel\label
\let\MainRef\ref
\expandafter\def\csname StrictKey:thm:main\endcsname{strict:thm:main}
\newcommand{\StrictLabelKey}[1]{%
  \ifcsname StrictKey:#1\endcsname\csname StrictKey:#1\endcsname\else#1\fi}
\newcommand{\StrictLabel}[1]{\MainLabel{\StrictLabelKey{#1}}}
\newcommand{\StrictRef}[1]{\MainRef{\StrictLabelKey{#1}}}

\title{Counterexamples to two conjectures in the representation theory of algebras}
\author{Qiyue Tang}
\date{5 December 2026}
\hypersetup{
  pdftitle={Counterexamples to two conjectures in the representation theory of algebras},
  pdfauthor={Qiyue Tang},
  pdfkeywords={Prüfer modules, Artin algebras, degeneration of algebras, strict wildness}
}

\begin{document}
\maketitle
\begin{abstract}
We disprove Ringel's conjecture on Pr\"ufer modules (2007) and the
strict-wildness assertion of Gei\ss's degeneration conjecture (2023).
\end{abstract}
\begingroup
\makeatletter
\renewcommand{\thefootnote}{}
\long\def\@makefntext#1{\noindent#1}
\makeatother
\footnotetext{\textbf{Mathematics Subject Classification (2020).}
Primary 16G60. Secondary 16D70, 16D90, 16G10, 16G20, 16S80.
\par\noindent\textbf{Keywords.} Pr\"ufer modules, Artin algebras, take-off subcategories,
degeneration of algebras, strict wildness.}
\endgroup
\tableofcontents

\clearpage
\part{Ringel's conjecture on Pr\"ufer modules (2007)}
\begingroup
\PartContents{ringeltoc}
\section{Introduction}\label{sec:introduction}

We give counterexamples to Ringel's conjecture
\cite[\S6.4]{Ringel2009} using triangular algebras associated
with finite extensions of fields. In each example, the
automorphism group of the chosen indecomposable module acts
transitively on the relevant embeddings, and every resulting
ladder splits.

Pr\"ufer modules appeared in Ringel's study of infinite-dimensional
representations of hereditary algebras
\cite[p.~326]{Ringel1979}. In the tame hereditary case, they arise
from simple regular modules and their indecomposable divisible
extensions, in analogy with Pr\"ufer groups. The later theory of endofinite modules relates
infinite-length modules to finite-length representation theory.
Crawley--Boevey developed this viewpoint in \cite{CrawleyBoevey1992},
and Krause studied generic modules over Artin algebras in
\cite{Krause1998}. Here a module is endofinite when its length over
its endomorphism ring is finite, and a generic module is an
indecomposable endofinite module of infinite ordinary length.

In \cite{Ringel2007}, Ringel introduced a construction by repeated
pushouts from two homomorphisms $w,v:U_0\to U_1$, with $w$ injective
and with nonzero finite-length cokernel. The construction produces
a module $P(w,v)$ with a surjective, locally nilpotent endomorphism
whose kernel has nonzero finite length. Such a module is called a
\emph{Pr\"ufer module}. A module has \emph{finite type} if it is a
direct sum of copies of finitely many finite-length indecomposable
modules. We use $\Nzero=\{0,1,2,\ldots\}$, and parenthesized
superscripts denote direct sums. In particular, for a nonzero
finite-length module $H$, the direct sum $H^{(\Nzero)}$ with
the left shift is a Pr\"ufer module of finite type.

Ringel's 2009 account of his July 2007 Lhasa lecture proves that,
over an Artin algebra, a Pr\"ufer module is not of finite type precisely when every
direct product of infinitely many copies of it has a generic
direct summand \cite[\S3.4]{Ringel2009}. This gives a way to
seek generic modules from maps between finite-length modules.
To find suitable pairs $w,v$, he considered minimal infinite
submodule-closed subcategories.
Their existence was later proved in \cite[Theorem~1]{Ringel2012},
using the Gabriel--Roiter measure developed in \cite{Ringel2005}.
Recent work of Lukas \cite{Lukas2026} studies a related
construction of Pr\"ufer objects through envelopes in filtration
categories of semibricks.

All modules in this paper are unital left modules. For an Artin
algebra $\Lambda$, write $\modu\Lambda$ for its category of
finite-length modules and $\ell_\Lambda(M)$ for the composition
length of $M$. The socle $\soc M$ is the sum of its simple
submodules. A \emph{take-off subcategory}, in the terminology of
\cite[\S6]{Ringel2009}, is a full subcategory of $\modu\Lambda$
closed under isomorphisms, finite direct sums and submodules, with
infinitely many isomorphism classes of indecomposable objects,
and minimal among subcategories with these properties. For an
indecomposable $U$ in such a subcategory and a simple module $S$,
the conjectured implication is
\begin{equation}\label{eq:conjecture}
 S^{\oplus7}\hookrightarrow U
 \quad\Longrightarrow\quad
 \text{some embeddings }w,v:S\to U
 \text{ have }P(w,v)\text{ not of finite type}.
\end{equation}
The ambient algebra in \cite[\S6]{Ringel2009} is an
Artin algebra of infinite representation type.

Ringel showed in the same section that six copies do not suffice,
using an indecomposable preprojective module over a quiver of
type $\widetilde E_8$ \cite[\S6.4]{Ringel2009}. That module is
not faithful, and all the ladder modules produced from its
embeddings have finite type. This explains the proposed
threshold seven.

We prove the following theorem. The two diagonal idempotents of a
triangular algebra are denoted by $e_1,e_2$, in that order.

\begin{theorem}\label{thm:main}
Let $K/k$ be a finite extension of fields of degree $d\ge7$, and put
\[
 A=\begin{pmatrix}K&0\\K&k\end{pmatrix},
 \qquad U=Ae_1,\qquad S=Ae_2.
\]
The lower-left entry has its natural $k$--$K$ bimodule structure.
Identify $U$ with $K\oplus K$, and set $H=U/(0\oplus k)$.
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A$ is a connected hereditary Artin algebra of infinite
representation type, with $\dim_k A=2d+1$.
\item $S$ is simple, $U$ is indecomposable,
$\End_A(U)\cong K$, and $\soc U\cong S^{\oplus d}$.
Take-off subcategories of $\modu A$ exist, and every one contains $U$.
\item $\ell_A(H)=d$, $\End_A(H)\cong k$, and
$\Ext_A^i(H,H)=0$ for every $i>0$. For every ordered pair of
embeddings $w,v:S\to U$, the associated Pr\"ufer module and its
specified endomorphism $\phi$ satisfy
\[
 (P(w,v),\phi)\cong\bigl(H^{(\Nzero)},\sigma\bigr),
 \qquad
 \sigma(h_0,h_1,h_2,\ldots)=(h_1,h_2,h_3,\ldots).
\]
\end{enumerate}
\end{theorem}

Taking $k=\mathbb Q$ and $K=\mathbb Q(\sqrt[7]{2})$ gives a
$15$-dimensional algebra satisfying all hypotheses of
\eqref{eq:conjecture}, while every pair in its conclusion gives
a module of finite type. The degree of the extension can be
arbitrarily large, so the same obstruction applies to every
fixed replacement for seven.

\begin{corollary}\label{cor:threshold}
For each integer $N\ge1$, there are a finite-dimensional
$\mathbb Q$-algebra $A$, an indecomposable module $U$ in a
take-off subcategory of $\modu A$, and a simple module $S$ such
that $S^{\oplus N}$ embeds in $U$ and every pair of embeddings
$S\to U$ yields a Pr\"ufer module of finite type.
\end{corollary}

The splitting observation for pairs $v=\beta w$, with
$\beta\in\End(U_1)$, is due to Ringel
\cite[\S2, Example~(3)]{Ringel2007}. We give its full pushout
calculation in Section~\ref{sec:ladder}. For the algebras in
Theorem~\ref{thm:main}, every embedding pair has this form.
The take-off condition follows from the ideals of $A$ and an
evaluation embedding of its regular module.

\section{The ladder for an extendable map}\label{sec:ladder}

We first fix the maps in the ladder construction. Starting with
$w_0=w:U_0\to U_1$ injective and $v_0=v:U_0\to U_1$, assume
that $C=U_1/w(U_0)$ is nonzero and has finite length.
For $n\ge0$, define successive pushouts by
\begin{equation}\label{eq:pushout-quotient}
 U_{n+2}=
 (U_{n+1}\oplus U_{n+1})/
 \{(v_n(z),-w_n(z)):z\in U_n\},
\end{equation}
with
\[
 w_{n+1}(x)=[(x,0)],\qquad v_{n+1}(y)=[(0,y)].
\]
Thus $v_{n+1}w_n=w_{n+1}v_n$. Every $w_n$ is injective,
and its cokernel is naturally isomorphic to $C$.
Indeed, in \eqref{eq:pushout-quotient}, a
relation with second coordinate zero has $w_n(z)=0$, and
quotienting further by the first summand leaves
$U_{n+1}/w_n(U_n)$.

Let $U_\infty$ be the direct limit along the $w_n$, and identify
the $U_n$ with their images in it. The $v_n$ induce $v_\infty$.
Commutativity makes the induced maps
\[
 \lambda_n:U_n/U_0\longrightarrow U_{n+1}/U_1
 \qquad(n\ge1)
\]
well defined by $z+U_0\mapsto v_n(z)+U_1$.
The map $\lambda_1$ is the cokernel
isomorphism supplied by the first pushout. For $n\ge2$, the
maps induced by $v_{n-1},v_n$ give a map between the exact rows
\[
\begin{aligned}
0&\longrightarrow U_{n-1}/U_0\longrightarrow U_n/U_0
  \longrightarrow U_n/U_{n-1}\longrightarrow0,\\
0&\longrightarrow U_n/U_1\longrightarrow U_{n+1}/U_1
  \longrightarrow U_{n+1}/U_n\longrightarrow0.
\end{aligned}
\]
The left map is $\lambda_{n-1}$, and the right map is the
cokernel isomorphism from the pushout. Suppose inductively that
$\lambda_{n-1}$ is an isomorphism. An element in the kernel of
the middle map has zero image in the right quotient, so it comes
from the left term, where injectivity forces it to be zero.
To lift an element of the lower middle term, first lift its
image in the right quotient, then correct the difference by a
lift from the left term. This proves surjectivity of the middle
map. Thus every $\lambda_n$ is an isomorphism. These maps
commute with the inclusions, so passage to the union gives
an isomorphism
\[
 \bar v:U_\infty/U_0\longrightarrow U_\infty/U_1.
\]
The ladder Pr\"ufer module and its endomorphism are
\begin{equation}\label{eq:prufer-definition}
 P(w,v)=U_\infty/U_0,
 \qquad \phi=\bar v^{-1}p,
\end{equation}
where $p:U_\infty/U_0\to U_\infty/U_1$ is the quotient map.
It is surjective and has kernel $U_1/U_0\cong C$, so the
same holds for $\phi$. Moreover, $\phi$ sends $U_n/U_0$ into
$U_{n-1}/U_0$ for $n\ge2$ and annihilates $U_1/U_0$.
Every element lies in some $U_n/U_0$, which proves local
nilpotence.
The following calculation also identifies this endomorphism.

\begin{lemma}[Ringel's splitting observation]\label{lem:ladder}
Let $R$ be a ring, $w:S\to U$ a monomorphism, and
$C=U/w(S)$ a nonzero module of finite length. If
$v=\beta w$ for $\beta\in\End_R(U)$, then
\[
 (P(w,v),\phi)\cong\bigl(C^{(\Nzero)},\sigma\bigr),
\]
where $\sigma$ is the left shift. In particular $P(w,v)$ has
finite type.
\end{lemma}

\begin{proof}
Let $q:U\to C$ be the quotient map. We realize the entire ladder
by
\[
 U_0=S,\qquad U_n=U\oplus C^{\oplus(n-1)}\quad(n\ge1),
\]
and, for $n\ge1$, by the maps
\begin{align}
 w_n(u,c_1,\ldots,c_{n-1})
   &=(u,c_1,\ldots,c_{n-1},0),\label{eq:model-w}\\
 v_n(u,c_1,\ldots,c_{n-1})
   &=(\beta u,q(u),c_1,\ldots,c_{n-1}).\label{eq:model-v}
\end{align}
These maps are $R$-linear, and their squares commute.

For the first square, consider
\[
 0\longrightarrow S
 \xrightarrow{\ (w,v)\ }U\oplus U
 \xrightarrow{\ (x,y)\mapsto(\beta x-y,q(x))\ }
 U\oplus C\longrightarrow0.
\]
The first map is injective. Given $(a,c)\in U\oplus C$,
choose $x$ with $q(x)=c$ and set $y=\beta x-a$; this proves
surjectivity of the second map. If its value is zero, then
$x=w(s)$ for a unique $s\in S$ and $y=\beta w(s)=v(s)$.
The sequence is therefore exact, which proves the pushout
property of the first square.

For $n\ge1$, let
\[
 \pi_n:U_{n+1}\oplus U_{n+1}\longrightarrow U_{n+2},
 \qquad \pi_n(x,y)=v_{n+1}(x)-w_{n+1}(y).
\]
Writing $x=(u,c_1,\ldots,c_n)$ and
$y=(u',c'_1,\ldots,c'_n)$ gives
\begin{equation}\label{eq:pushout-coordinates}
 \pi_n(x,y)=
 (\beta u-u',q(u)-c'_1,c_1-c'_2,\ldots,c_{n-1}-c'_n,c_n).
\end{equation}
The vector $(a,b_1,\ldots,b_{n+1})$ is the image of
\[
 x=(0,b_2,\ldots,b_{n+1}),\qquad
 y=(-a,-b_1,0,\ldots,0).
\]
Thus $\pi_n$ is surjective. Its kernel is described by
\[
 c_n=0,\quad u'=\beta u,\quad c'_1=q(u),\quad
 c'_{j+1}=c_j\quad(1\le j<n).
\]
These equations say exactly that
$x=w_n(z)$ and $y=v_n(z)$ for
$z=(u,c_1,\ldots,c_{n-1})\in U_n$. Since $w_n$ is injective,
\[
 0\longrightarrow U_n
 \xrightarrow{\ (w_n,v_n)\ }U_{n+1}\oplus U_{n+1}
 \xrightarrow{\ \pi_n\ }U_{n+2}\longrightarrow0
\]
is exact. Consequently every square in
\eqref{eq:model-w}--\eqref{eq:model-v} is the required pushout.
Uniqueness of pushouts identifies this model compatibly with
all horizontal and vertical maps of the ladder.

The horizontal inclusions now give
\[
 U_\infty=U\oplus\bigoplus_{j\ge1}C,
 \qquad
 P(w,v)=U_\infty/w(S)
       \cong\bigoplus_{j\ge0}C.
\]
On the limit the other map is
\[
 v_\infty(u,c_1,c_2,\ldots)
  =(\beta u,q(u),c_1,c_2,\ldots).
\]
After quotienting the target by $U_1=U$, its first coordinate
vanishes. Hence $\bar v$ in \eqref{eq:prufer-definition}
identifies the coordinates indexed by $0,1,\ldots$ with those
indexed by $1,2,\ldots$, in their order. The map $p$ deletes
the initial coordinate, so $\phi=\bar v^{-1}p$ is $\sigma$.
The shift is surjective, has kernel the first copy of $C$,
and kills every vector after finitely many iterations, because
vectors in a direct sum have finite support. Finally, decomposing
the finite-length module $C$ into indecomposables shows that
$C^{(\Nzero)}$ has finite type.
\end{proof}

\section{The triangular algebra}\label{sec:algebra}

Fix a finite extension $K/k$ of degree $d\ge7$. Multiplication
in $A$ is
\begin{equation}\label{eq:multiplication}
 \begin{pmatrix}a&0\\m&b\end{pmatrix}
 \begin{pmatrix}a'&0\\m'&b'\end{pmatrix}
 =\begin{pmatrix}aa'&0\\ma'+bm'&bb'\end{pmatrix}.
\end{equation}
Its Jacobson radical and semisimple quotient are
\[
 J=\begin{pmatrix}0&0\\K&0\end{pmatrix},\qquad
 J^2=0,\qquad A/J\cong K\times k.
\]
Indeed, the displayed ideal is nilpotent and the quotient is
semisimple. Commuting with $e_1,e_2$ forces a central element
to be diagonal. Its diagonal entries $a\in K,b\in k$ satisfy
$ma=bm$ for every $m\in K$, so taking $m=1$ gives $a=b\in k$.
Thus the center is $Z(A)=k$, and $A$ is a connected Artin algebra of
$k$-dimension $2d+1$.

A left $A$-module is a triple $(V,W,f)$, where $V$ is a
$K$-vector space, $W$ is a $k$-vector space, and $f:V\to W$
is $k$-linear. Its underlying space is $V\oplus W$, with action
\begin{equation}\label{eq:module-action}
 \begin{pmatrix}a&0\\m&b\end{pmatrix}(x,y)
       =(ax,f(mx)+by).
\end{equation}
The identity acts trivially, and associativity follows from
$f(ma'x)+bf(m'x)=f((ma'+bm')x)$ and
\eqref{eq:multiplication}.
Conversely, the summands $e_1M,e_2M$ of any $A$-module $M$
give $V,W$, and the lower-left element $1\in K$ gives $f$;
its element $m$ acts as $x\mapsto f(mx)$. A morphism
$(V,W,f)\to(V',W',f')$ is a pair $(r,s)$ satisfying
\[
 r:V\to V'\text{ is }K\text{-linear},\qquad
 s:W\to W'\text{ is }k\text{-linear},\qquad sf=f'r.
\]
Indeed, commutation with $e_1,e_2$ forces the two components,
and commutation with diagonal elements forces their stated
linearity. The lower-left entry $1$ gives $sf=f'r$; this
identity and $K$-linearity of $r$ then give compatibility
with every lower-left entry.
In this description
\[
 U=(K,K,\id),\qquad S=(0,k,0),\qquad
 T=(K,0,0)
\]
are the two indecomposable projectives $U,S$ and the other
simple module $T$. The simple modules are exactly $S,T$,
by the description of $A/J$.

\begin{lemma}\label{lem:hereditary}
The algebra $A$ is hereditary. If $M=(V,W,f)$ with
$n=\dim_K V$ and $m=\dim_k W$ finite, it has a projective
resolution
\begin{equation}\label{eq:resolution}
 0\longrightarrow S^{\oplus dn}
 \longrightarrow U^{\oplus n}\oplus S^{\oplus m}
 \longrightarrow M\longrightarrow0.
\end{equation}
\end{lemma}

\begin{proof}
Choose bases of $V$ over $K$ and $W$ over $k$. The middle
module in \eqref{eq:resolution} can be written
$(V,V\oplus W,x\mapsto(x,0))$, where the second copy of $V$
is regarded as a $k$-space. The final map is the identity on
$V$ and sends $(x,y)$ to $f(x)+y$ at the second vertex. It is
a surjective module map. Its kernel is supported at the second
vertex and is the graph
\[
 \{(x,-f(x)):x\in V\}\subset V\oplus W.
\]
This graph has $k$-dimension $dn$, so the kernel is
$S^{\oplus dn}$, which is projective. The same construction
with arbitrary bases gives a projective resolution of length
at most one for every $A$-module. This proves heredity.
\end{proof}

\subsection{Infinite representation type}

We will use the following elementary parameter-counting fact.

\begin{lemma}\label{lem:dependence}
Let $k$ be a field and let $N>g\ge1$ be integers. If
$r_1,\ldots,r_N\in k(z_1,\ldots,z_g)$, then a nonzero
polynomial $F\in k[X_1,\ldots,X_N]$ satisfies
$F(r_1,\ldots,r_N)=0$. This relation holds at every parameter
point where a chosen common denominator of the $r_i$ is nonzero.
\end{lemma}

\begin{proof}
Write $r_i=p_i/Q$ with $p_i,Q\in k[z_1,\ldots,z_g]$
and $Q\ne0$. Choose $D\ge1$ bounding the total degrees of
$Q$ and all nonzero $p_i$. For a positive
integer $L$ and a multi-index $a=(a_1,\ldots,a_N)$ with
$a_i\ge0$ and $|a|=\sum_i a_i\le L$, the expression
\[
 Q^Lr_1^{a_1}\cdots r_N^{a_N}
 =Q^{L-|a|}p_1^{a_1}\cdots p_N^{a_N}
\]
is a polynomial of total degree at most $DL$. There are
$\binom{N+L}{N}$ expressions, whereas the space of polynomials
in $g$ variables of degree at most $DL$ has dimension
$\binom{g+DL}{g}$. As polynomials in $L$, these two quantities
have degrees $N$ and $g$, respectively, with positive leading
coefficients. For large $L$ the first is larger, so the
expressions have a nontrivial $k$-linear relation. Dividing
by $Q^L$ gives the required $F$. It is nonzero because its
formal monomials $X^a$ are distinct. The cleared relation is
a polynomial identity, so it can be evaluated whenever $Q\ne0$.
\end{proof}

\begin{proposition}\label{prop:infinite}
The algebra $A$ has infinite representation type.
\end{proposition}

\begin{proof}
First suppose that $k$ is infinite. Consider modules with
vertex spaces $V=K$ and $W=k^2$. Their structure maps form
$\Hom_k(K,k^2)\cong k^{2d}$. If $\rho_u$ denotes multiplication
by $u\in K^\times$ on $K$, the morphism description gives
\begin{equation}\label{eq:orbit}
 \begin{aligned}
 (K,k^2,f)\cong(K,k^2,f')
 &\quad\Longleftrightarrow\quad f'=h f\rho_{u^{-1}}\\
 &\hspace{26mm}\text{for some }u\in K^\times, h\in\GL_2(k).
 \end{aligned}
\end{equation}

Choose a $k$-basis $b_1=1,b_2,\ldots,b_d$ of $K$. Let $M(z)$
be the matrix of multiplication by $\sum_i z_i b_i$, with
$z_1,\ldots,z_d$ independent variables. Its entries are linear
polynomials. The polynomial $\Delta(z)=\det M(z)$ satisfies
$\Delta(1,0,\ldots,0)=1$. If
$u=\sum_{i=1}^d u_i b_i\ne0$, multiplication by $u$ is
invertible, so $\Delta(u_1,\ldots,u_d)\ne0$. In the rational
function field,
\[
 M(z)^{-1}=\frac{\adj M(z)}{\Delta(z)}.
\]
Fix a $2\times d$ matrix $F$ representing one map $f$, and
let $B$ be a $2\times2$ matrix of four independent variables.
The $2d$ entries of $BFM(z)^{-1}$ are rational functions in
$d+4$ variables, with common denominator $\Delta(z)$.
Since $2d>d+4$, Lemma~\ref{lem:dependence} gives a nonzero
polynomial $P_F$ in $2d$ variables that vanishes on every
matrix in the orbit of $F$ in \eqref{eq:orbit}.

If there were only finitely many such orbits, represented by
$F_1,\ldots,F_s$, the nonzero product
$\prod_{i=1}^sP_{F_i}$ would vanish at every point of $k^{2d}$.
A nonzero polynomial over an infinite field cannot do so.
For completeness, the univariate assertion follows from the
bound on the number of roots. For several variables, write the
polynomial in its last variable. At every choice of the other
variables all its coefficients must vanish, by the univariate
assertion; induction on the number of variables proves the claim.
Thus there are infinitely many module isomorphism classes of
total $k$-dimension $d+2$. If $A$ had only $r$ indecomposable
isomorphism classes, Krull--Schmidt would determine a module
of this dimension by $r$ nonnegative multiplicities, each at
most $d+2$. There would be at most $(d+3)^r$ classes, a
contradiction.

Now let $k=\mathbb F_q$ be finite. For each positive integer
$n$, fix $V=K^n$ and $W=k^{2n}$. There are $q^{2dn^2}$
structure maps $V\to W$. The group
$\GL_n(K)\times\GL_{2n}(k)$ has order strictly less than
$q^{(d+4)n^2}$, and its orbits are exactly the module
isomorphism classes. Each orbit has at most the group order
many elements, so the number of classes is strictly greater
than
\[
 q^{(d-4)n^2}.
\]
All these modules have total $k$-dimension $(d+2)n$. If there
were $r$ indecomposable isomorphism classes, Krull--Schmidt
would instead bound the number of classes by
\[
 \bigl((d+2)n+1\bigr)^r.
\]
Taking logarithms to base $q$, the lower bound grows as a
positive multiple of $n^2$, whereas the logarithm of the
upper bound grows as $r\log_q((d+2)n+1)$. They contradict
one another for sufficiently large $n$.
\end{proof}

\section{Membership in take-off subcategories}\label{sec:takeoff}

We use the following existence theorem in its Artin-algebra form.

\begin{theorem}[Ringel {\cite[Theorem~1]{Ringel2012}}]\label{thm:existence}
Let $\Lambda$ be an Artin algebra. Every full subcategory of
$\modu\Lambda$ closed under isomorphisms, finite direct sums
and submodules, and containing infinitely many isomorphism
classes of indecomposable objects, contains a take-off
subcategory.
\end{theorem}

We next determine the membership of $U$ directly.

\begin{lemma}\label{lem:ideals}
Every nonzero two-sided ideal $I$ of $A$ contains $J$.
Consequently $A/I$ is semisimple for every such ideal $I$,
and every non-simple indecomposable finite-length $A$-module
is faithful.
\end{lemma}

\begin{proof}
Choose a nonzero matrix
$x=\left(\begin{smallmatrix}a&0\\m&b\end{smallmatrix}\right)\in I$.
If $a\ne0$, then $e_1xe_1=ae_1\in I$, and multiplication
by $a^{-1}e_1$ gives $e_1\in I$. Every element of $J$ is
fixed by right multiplication by $e_1$, so $J\subset I$.
If $b\ne0$, the same argument gives $e_2\in I$, and left
multiplication by $e_2$ gives $J\subset I$.
In the remaining case $a=b=0$ and $m\ne0$. For every $c\in K$,
\[
 \begin{pmatrix}0&0\\m&0\end{pmatrix}
 \begin{pmatrix}m^{-1}c&0\\0&0\end{pmatrix}
 =\begin{pmatrix}0&0\\c&0\end{pmatrix}\in I.
\]
This also proves $J\subset I$.

The algebra $A/I$ is therefore a quotient of $K\times k$,
so it is semisimple. If a non-simple indecomposable module
$M$ had nonzero annihilator $\Ann_A(M)$, it would be a
module over a semisimple quotient. It would be semisimple,
and its indecomposability would make it simple. This
contradiction proves $\Ann_A(M)=0$.
\end{proof}

\begin{proposition}\label{prop:membership}
Every full subcategory $\mathcal C\subset\modu A$ closed under
isomorphisms, finite direct sums and submodules, with
infinitely many indecomposable isomorphism classes, contains
the regular module ${}_AA$. In particular, take-off
subcategories exist and each contains $U$.
\end{proposition}

\begin{proof}
There are exactly two simple $A$-modules up to isomorphism.
Hence $\mathcal C$ contains a non-simple indecomposable
module $M$. By Lemma~\ref{lem:ideals}, it is faithful.
Choose a $k$-basis $m_1,\ldots,m_t$ of $M$. The map
\[
 \eta:{}_AA\longrightarrow M^{\oplus t},
 \qquad a\longmapsto(am_1,\ldots,am_t)
\]
is $A$-linear, since $\eta(ba)=b\eta(a)$. If $\eta(a)=0$,
then $a$ kills every basis vector and hence all of $M$;
faithfulness gives $a=0$. Thus $\eta$ is injective.
The closure properties of $\mathcal C$ give
${}_AA\in\mathcal C$, and then $U=Ae_1\in\mathcal C$ because
$Ae_1$ is a left submodule of $A$.

Proposition~\ref{prop:infinite} and
Theorem~\ref{thm:existence}, applied to $\modu A$, provide
a take-off subcategory. The preceding argument applies to
each such subcategory.
\end{proof}

\section{All pairs of embeddings}\label{sec:all-pairs}

\begin{lemma}\label{lem:modules}
The modules $U,S,H$ in Theorem~\ref{thm:main} satisfy
\[
 \End_A(U)\cong K,\qquad
 \soc U\cong S^{\oplus d},\qquad
 \ell_A(U)=d+1,
\]
and
\[
 \End_A(H)\cong k,\qquad \ell_A(H)=d,\qquad
 \Ext_A^i(H,H)=0\quad(i>0).
\]
\end{lemma}

\begin{proof}
In the triple $U=(K,K,\id)$, a module endomorphism has a
$K$-linear first component $x\mapsto xc$ for some $c\in K$.
Compatibility with the identity structure map forces its
second component to be $y\mapsto yc$. Conversely, these
maps are $A$-linear by \eqref{eq:module-action}. Thus
$\End_A(U)\cong K$. A decomposition of $U$ into two nonzero
summands would give a nontrivial idempotent in this field,
so $U$ is indecomposable.

If a submodule of $U$ has nonzero first component, that
component is the whole $K$; the identity structure map then
forces its second component to be the whole $K$. Every
proper submodule is consequently supported at the second
vertex. The sum of all simple submodules is $0\oplus K$,
which is $S^{\oplus d}$, and the quotient by it is $T$.
It follows that $\ell_A(U)=d+1$.

Write $\pi:K\to K/k$ for the quotient map. Then
$H=(K,K/k,\pi)$. An endomorphism of $H$ has first component
$x\mapsto xc$ for $c\in K$. Since $\pi$ is surjective,
the second component is uniquely determined by
$\pi(x)\mapsto\pi(xc)$. This is well defined exactly when
$kc\subset k$, which is equivalent to $c\in k$.
Thus $\End_A(H)=k$, so $H$ is indecomposable, and quotienting
$U$ by one copy of $S$ gives $\ell_A(H)=d$.

Let $\iota:S\to U$ be $s\mapsto(0,s)$. Apply
$\Hom_A(-,H)$ to
\[
 0\longrightarrow S\xrightarrow{\ \iota\ }U
 \longrightarrow H\longrightarrow0.
\]
Since $U$ is projective, the resulting exact sequence ends in
\[
 \Hom_A(U,H)\longrightarrow\Hom_A(S,H)
 \longrightarrow\Ext_A^1(H,H)\longrightarrow0.
\]
A map $U\to H$ is uniquely given by a scalar $c\in K$,
with components $x\mapsto xc$ and $y\mapsto\pi(yc)$.
A map $S\to H$ is uniquely determined by the image of $1$,
an arbitrary element of $K/k$. Under these identifications
the restriction map is $K\to K/k$, $c\mapsto\pi(c)$.
It is surjective, so $\Ext_A^1(H,H)=0$. The modules $S,U$
in the displayed sequence are projective, so all higher
$\Ext_A^i(H,H)$ vanish as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:algebra} proves part~\textup{(i)}.
Lemma~\ref{lem:modules} and
Proposition~\ref{prop:membership} prove part~\textup{(ii)}
and the assertions about $H$ in part~\textup{(iii)}.
It remains to determine every embedding pair.

An $A$-linear map $S\to U$ has first component zero and
second component a $k$-linear map $k\to K$. Hence all
embeddings are precisely
\[
 w_a(s)=(0,as),\qquad a\in K^\times.
\]
For any $a,b\in K^\times$, the automorphism
\[
 \beta(x,y)=(xa^{-1}b,ya^{-1}b)
\]
of $U$ satisfies $w_b=\beta w_a$.
Lemma~\ref{lem:ladder} therefore gives
\[
 (P(w_a,w_b),\phi)
 \cong\bigl((U/w_a(S))^{(\Nzero)},\sigma\bigr).
\]
Simultaneous multiplication on both components of $U$ by
$a^{-1}$ carries $w_a(S)$ to $0\oplus k$. It induces an
isomorphism $U/w_a(S)\to H$. Applying it to every direct
summand commutes with the left shift, proving the stated
isomorphism with $(H^{(\Nzero)},\sigma)$. This applies to
all ordered pairs, including the pairs with $w_a,w_b$
interchanged.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
Choose $d\ge\max\{7,N\}$ and put
$k=\mathbb Q$ and $K=\mathbb Q(\alpha)$ with $\alpha^d=2$.
The polynomial $X^d-2$ is Eisenstein at $2$: every
non-leading coefficient is divisible by $2$, and its
constant term is not divisible by $4$. Thus $[K:k]=d$.
Apply Theorem~\ref{thm:main} and use
$S^{\oplus N}\subset S^{\oplus d}\cong\soc U$.
\end{proof}

\begin{example}\label{ex:rational}
For $K=\mathbb Q(\alpha)$ with $\alpha^7=2$, a concrete
embedding $S^{\oplus7}\to U$ is
\[
 (s_0,\ldots,s_6)\longmapsto
 \left(0,\sum_{i=0}^6s_i\alpha^i\right).
\]
The seven powers are linearly independent by the irreducibility
of $X^7-2$. In this example
\[
 \dim_{\mathbb Q}A=15,\quad
 \dim_{\mathbb Q}U=14,\quad
 \dim_{\mathbb Q}H=13,
 \qquad \ell_A(U)=8,\quad\ell_A(H)=7.
\]
For every prime power $q$, the extension
$\mathbb F_{q^7}/\mathbb F_q$ gives the same dimensions and
composition lengths over $\mathbb F_q$.
\end{example}

\begin{remark}
The two endomorphism actions on $\Hom_A(S,U)$ explain the
socle multiplicity in these examples. The space is $K$,
with $\End_A(U)=K$ acting by postcomposition and
$\End_A(S)=k$ acting by precomposition. Thus
\[
 \dim_{\End_A(S)}\Hom_A(S,U)=d,
 \qquad
 \dim_{\End_A(U)}\Hom_A(S,U)=1.
\]
The first dimension is the multiplicity of $S$ in $\soc U$.
The second makes $\Aut_A(U)=K^\times$ transitive on the
nonzero maps $S\to U$, and every such pair satisfies
Ringel's splitting criterion.
\end{remark}

\endgroup

\clearpage
\part{Gei\ss's degeneration conjecture (2023)}
\begingroup
\PartContents{geisstoc}
\let\label\StrictLabel
\let\ref\StrictRef
\section{Introduction}\label{sec:intro}

Let $k$ be an algebraically closed field. A multiplication on a fixed
finite-dimensional vector space is described by structure constants,
and a change of basis gives an isomorphic algebra. This realizes
isomorphism classes as general linear group orbits in the space of
algebra structures. A degeneration of an algebra $A$ is an algebra $B$
whose structure belongs to the Zariski closure of the orbit of $A$.
The relation between this geometric order and representation type is
part of the deformation theory of finite-dimensional algebras.

Gabriel proved that finite representation type is an open condition
\cite{Gabriel1975}. In particular, a deformation of a
representation-finite algebra is representation-finite. Gei\ss\ proved
the corresponding assertion for tameness: if $B$ is a degeneration of
$A$ and $B$ is tame, then $A$ is tame \cite{Geiss1995}. His proof uses
dimensions of module varieties and their strata defined by bounds on
endomorphism dimensions. Together with Drozd's tame--wild dichotomy
\cite{Drozd1980}, this says that a degeneration of a wild algebra is
wild. Gei\ss's subsequent survey presents these results in the common
geometric setting of algebra and module schemes
\cite[Sections~3.8 and~4]{Geiss1996}.

Strict wildness distinguishes a stronger categorical property within
wild representation type. Ordinary wildness requires an exact
representation embedding of finite-dimensional modules over the free
associative algebra $\freealg$, preserving indecomposability and reflecting isomorphism
classes. Strict wildness requires the embedding to be fully faithful.
Han introduced controlled wildness, which allows extra morphisms
factoring through a specified additive subcategory and lying in the
radical of the module category \cite{Han2001}. This notion applies in
particular to wild local algebras and wild algebras with radical square
zero. Thus morphism spaces, as well as isomorphism classes of objects,
enter the comparison between these forms of wildness.

The hierarchy on page~310 of the version of 29 December 2023 of
Schr\"oer's \emph{Atlas of finite-dimensional algebras}
\cite{SchroerAtlas2023} places strictly wild algebras above controlled
wild algebras, followed by wild algebras and the tame growth classes.
Conjecture~15.48, attributed there to Gei\ss, asserts that representation
type becomes at least as complex under degeneration. At the highest
step of the displayed hierarchy, this entails the implication
\begin{equation}\label{eq:claimed-implication}
 A\text{ strictly wild},\qquad
 B\in\overline{\mathcal O_A}
 \quad\Longrightarrow\quad B\text{ strictly wild}.
\end{equation}
Here $\mathcal O_A$ denotes the change-of-basis orbit of $A$.
We give an explicit counterexample to \eqref{eq:claimed-implication}.

For $d\geq 1$, write
\begin{equation}\label{eq:local-algebra}
 L_d=k[z_1,\ldots,z_{d-1}]/(z_i z_j\mid 1\leq i,j\leq d-1).
\end{equation}
This is the $d$-dimensional local algebra whose radical has square zero
and whose residue field is $k$. For $m\geq 3$, let $Q_m$ have two
vertices and $m$ arrows from the first vertex to the second, and put
$A_m=kQ_m$.

\begin{theorem}\label{thm:main}
For every integer $m\geq 3$, the following hold over every
algebraically closed field $k$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A_m$ is strictly wild and has dimension $m+2$.
\item $L_{m+2}\in\overline{\mathcal O_{A_m}}$.
\item $L_{m+2}$ is controlled wild and is not strictly wild.
\end{enumerate}
The degeneration is realized by a $k[t]$-algebra that is free of rank
$m+2$ as a $k[t]$-module and has fixed identity.
Both $A_m$ and $L_{m+2}$ are basic and connected.
\end{theorem}

The case $m=3$ gives the five-dimensional counterexample. The general
mechanism behind it is classical. Gabriel's closed-orbit result,
recorded as Proposition~15.41 of the Atlas, identifies
$\mathcal O_{L_d}$ as the unique closed orbit in dimension $d$;
Section~\ref{sec:contraction}
gives the explicit contraction of any $d$-dimensional unital algebra
to $L_d$. The local matrix-pair embedding used below already appears
in Gei\ss's proof of the tame-degeneration theorem
\cite[Section~2.2, example]{Geiss1995}. Combining these facts with the
obstruction to full embeddings into a local module category gives
the counterexample to the displayed hierarchy.

The number of simple modules in our family changes from two to one.
This is allowed by the orbit-closure definition in
\cite[Section~15.8]{SchroerAtlas2023}. Hajduk's comparison of ordinary
and idempotent-rigid degenerations explains the role of this change:
for basic algebras, idempotent rigidity is equivalent to ordinary
degeneration together with equality of the ranks of the Grothendieck
groups \cite{Hajduk2013}. The statement treated here uses ordinary
degeneration in the full space of algebra structures.

\section{Wildness and a local obstruction}\label{sec:wildness}

All algebras have an identity, all algebra homomorphisms preserve it,
and all modules are left modules. Write $k^*=k\setminus\{0\}$.
For an algebra $C$, let $J(C)$ be its Jacobson radical and
$\modu(C)$ its category of finite-dimensional left modules.
For a module $M$, let $\soc M$ be the sum of its simple submodules.
Set $R=\freealg$.
An object of $\modu(R)$ is a triple $(V,X,Y)$ consisting of a
finite-dimensional $k$-vector space $V$ and endomorphisms $X,Y$ of
$V$. A morphism
\[
 P:(V,X,Y)\longrightarrow(W,X',Y')
\]
is a $k$-linear map satisfying $PX=X'P$ and $PY=Y'P$.

\begin{definition}\label{def:wild}
A finite-dimensional algebra $C$ is \emph{wild} if there is a
faithful exact $k$-linear functor
\[
 F:\modu(R)\longrightarrow\modu(C)
\]
that takes nonzero indecomposable modules to indecomposable modules
and reflects isomorphism classes. It is \emph{strictly wild} if
there is a fully faithful exact $k$-linear functor with the same
source and target.
\end{definition}

For $C$-modules $M,N$, the categorical radical is
\begin{equation}\label{eq:radical-definition}
 \rad_C(M,N)=
 \{h\in\Hom_C(M,N)\mid
  1_M-gh\text{ is invertible for every }g\in\Hom_C(N,M)\}.
\end{equation}
For an additive subcategory $\mathcal C\subseteq\modu(C)$, denote by
$[\mathcal C](M,N)$ the subspace of maps from $M$ to $N$ that factor
through an object of $\mathcal C$.
Closure of $\mathcal C$ under finite direct sums makes this a
subspace.

\begin{definition}\label{def:controlled}
The algebra $C$ is \emph{controlled wild} if there are a faithful
exact $k$-linear functor $F:\modu(R)\to\modu(C)$ and an additive
subcategory $\mathcal C$ such that, for all $U,V\in\modu(R)$,
\begin{align}
 \Hom_C(FU,FV)
 &=F\Hom_R(U,V)\oplus[\mathcal C](FU,FV),
       \label{eq:controlled}\\
 [\mathcal C](FU,FV)&\subseteq\rad_C(FU,FV).
       \label{eq:control-radical}
\end{align}
The direct sum in \eqref{eq:controlled} is a direct sum of
$k$-vector spaces.
\end{definition}

These are the notions used in \cite[Section~2.2]{SchroerAtlas2023}.
For a module $S$, the notation $\add(S)$ means all direct summands of
finite direct sums of copies of $S$.

\begin{lemma}\label{lem:local}
Let $C$ be a finite-dimensional local algebra. Every pair of nonzero
objects $M,N\in\modu(C)$ satisfies $\Hom_C(M,N)\ne 0$.
Consequently $C$ is not strictly wild.
\end{lemma}

\begin{proof}
There is a unique simple left $C$-module $S$ up to isomorphism.
Since $M$ and $N$ have finite length, $M$ has a simple quotient and
$N$ has a simple submodule. Identifying both with $S$ gives maps
\[
 M\overset{p}{\twoheadrightarrow}S
   \overset{i}{\hookrightarrow}N.
\]
The composite $ip$ is nonzero: $p$ is surjective and $i$ is nonzero.
This proves the first assertion.

Let $U_0$ and $U_1$ be the one-dimensional $R$-modules on which $y$
acts by zero and $x$ acts by $0$ and $1$, respectively.
If $P:U_0\to U_1$ is $R$-linear, then $P0=1P$, so $P=0$.
Thus $\Hom_R(U_0,U_1)=0$.
A fully faithful $k$-linear functor $G:\modu(R)\to\modu(C)$ would
send both modules to nonzero objects, since
$\End_C(GU_i)\cong\End_R(U_i)=k$.
It would also give $\Hom_C(GU_0,GU_1)=0$, contrary to the first
assertion. Hence such a functor does not exist.
\end{proof}

\section{An explicit flat family}\label{sec:family}

Fix $m\geq 3$. Define $\mathcal A_m$ on the free $k[t]$-module
with basis $1,e,a_1,\ldots,a_m$ by taking $1$ as the identity and
setting
\begin{equation}\label{eq:family}
 e^2=te,\qquad ea_i=ta_i,\qquad
 a_i e=0,\qquad a_i a_j=0
 \quad(1\leq i,j\leq m).
\end{equation}

\begin{proposition}\label{prop:family}
The multiplication \eqref{eq:family} is associative.
For $c\in k$, let
$\mathcal A_m(c)=\mathcal A_m/(t-c)\mathcal A_m$.
Then
\[
 \mathcal A_m(c)\cong A_m\quad(c\ne 0),
 \qquad \mathcal A_m(0)\cong L_{m+2}.
\]
In particular, $L_{m+2}$ is a degeneration of $A_m$.
\end{proposition}

\begin{proof}
Let $U$ be the free $k[t]$-submodule spanned by $e,a_1,\ldots,a_m$,
and let $\ell:U\to k[t]$ be the $k[t]$-linear map determined by
$\ell(e)=1$ and $\ell(a_i)=0$.
The multiplication on $U$ is
\[
 uv=t\ell(u)v.
\]
For $u,v,w\in U$, its two triple products are
\[
 (uv)w=t\ell\bigl(t\ell(u)v\bigr)w
       =t^2\ell(u)\ell(v)w
       =u(vw).
\]
The associator is trilinear, and every associator involving $1$
vanishes. The multiplication is therefore associative on
$k[t]1\oplus U$. Its underlying module is free of rank $m+2$.
Tensoring with this module is a direct sum of $m+2$ copies of
the identity functor on $k[t]$-modules, so it preserves exact
sequences. Thus the family is flat over $k[t]$.

Write $e_1,e_2$ for the vertex idempotents of $A_m$ and
$a_i:1\to 2$ for its arrows. We compose paths so that
$e_2a_i=a_i=a_ie_1$. There are no paths of length two.
Thus $1,e_2,a_1,\ldots,a_m$, with $1=e_1+e_2$, form a basis of $A_m$,
with products
\[
 e_2^2=e_2,\qquad e_2a_i=a_i,\qquad
 a_i e_2=0,\qquad a_i a_j=0.
\]
For $c\ne 0$, define
\begin{equation}\label{eq:transport}
 g_c:\mathcal A_m(c)\longrightarrow A_m,
 \qquad 1\longmapsto 1,\quad e\longmapsto ce_2,
 \quad a_i\longmapsto a_i.
\end{equation}
It preserves the products: for example,
$g_c(e^2)=c^2e_2=g_c(e)^2$ and
$g_c(ea_i)=ca_i=g_c(e)g_c(a_i)$, and both sides vanish
for the other products in \eqref{eq:family}.
Its determinant in the displayed bases is $c$, so it is an
algebra isomorphism.

In the fibre at zero, the subspace
$J=ke\oplus\bigoplus_{i=1}^m ka_i$ satisfies $J^2=0$ and the
quotient algebra is $k$. An element $\lambda1+u$, with $u\in J$,
is invertible exactly when $\lambda\ne 0$: its inverse in that
case is $\lambda^{-1}1-\lambda^{-2}u$, while every element of
$J$ has square zero. Hence $J$ is the unique maximal ideal and
is the Jacobson radical. The map sending $z_i$ to $a_i$ for
$1\leq i\leq m$ and $z_{m+1}$ to $e$ identifies
$L_{m+2}$ with this fibre.

The structure constants in \eqref{eq:family} define a morphism
from the affine line to the space of $(m+2)$-dimensional algebra
structures. By \eqref{eq:transport}, its restriction to $k^*$
lies in $\mathcal O_{A_m}$. Since $k$ is algebraically closed,
$k^*$ is dense in the affine line. The inverse image of the
closed set $\overline{\mathcal O_{A_m}}$ is therefore the
whole affine line, so it contains zero. This proves
$L_{m+2}\in\overline{\mathcal O_{A_m}}$.
\end{proof}

An algebra is basic over $k$ if its semisimple
quotient is a product of copies of $k$, and it is connected if it
is not a product of two nonzero algebras. The span of the arrows
of $A_m$ is a square-zero ideal with semisimple quotient
$k\times k$. A nilpotent ideal is contained in the Jacobson
radical, and this semisimple quotient has zero radical;
hence the arrow ideal is exactly $J(A_m)$. Also,
$L_{m+2}/J(L_{m+2})=k$. Both are basic. To check connectedness
directly, a central element of $A_m$ has the form
$\alpha1+\beta e_2+\sum_i\gamma_i a_i$.
Commutation with $e_2$ forces all $\gamma_i$ to vanish;
commutation with $a_1$ then forces $\beta=0$.
Thus the centre of $A_m$ is $k1$, so it has no nontrivial central
idempotent. The algebra $L_{m+2}$ is local, so it too has no
nontrivial idempotent: for an idempotent $q$, either $q$ or
$1-q$ is a unit, forcing $q=1$ or $q=0$.
This proves connectedness of both fibres.

\section{The representation types of the fibres}\label{sec:fibres}

\begin{proposition}\label{prop:strict}
For $m\geq 3$, the algebra $A_m$ is strictly wild.
\end{proposition}

\begin{proof}
For $U=(V,X,Y)\in\modu(R)$, define $E(U)$ to be the
representation of $Q_m$ with vector space $V$ at each vertex
and arrow maps
\[
 I_V,\quad X,\quad Y,\quad 0,\ldots,0.
\]
Here $I_V$ is the identity of $V$. Explicitly, on the left module
$V\oplus V$, the idempotent $e_2$ acts as
$\operatorname{diag}(0,I_V)$, and an arrow with map $T$ acts
as $\left(\begin{smallmatrix}0&0\\ T&0\end{smallmatrix}\right)$.
These actions satisfy all the products of $A_m$.
On a morphism $P$ put
$E(P)=(P,P)$. This defines a $k$-linear functor to $\modu(A_m)$.
Exactness follows by taking the given exact sequence of vector
spaces at each vertex.

A morphism $E(U)\to E(U')$, where $U'=(W,X',Y')$, consists of
maps $P,Q:V\to W$ satisfying the arrow equations.
The first arrow gives $Q=P$. The second and third give
$PX=X'P$ and $PY=Y'P$. The remaining arrows impose no
conditions. Thus every such morphism is $E(P)$ for a unique
$R$-linear map $P:U\to U'$. The functor is fully faithful.
\end{proof}

\begin{proposition}\label{prop:controlled}
For $d\geq 4$, the algebra $L_d$ is controlled wild, with
control subcategory $\add(S)$ for its unique simple module
$S=L_d/J(L_d)$. It is not strictly wild.
\end{proposition}

\begin{proof}
The assertion about strict wildness follows from
Lemma~\ref{lem:local}. We construct the controlled embedding
and verify its morphisms.

For $U=(V,X,Y)\in\modu(R)$, put $F(U)=V\oplus V$.
Let the residue classes of $z_1,z_2,z_3$ act by
\begin{equation}\label{eq:local-action}
 Z_1=\begin{pmatrix}0&0\\ I_V&0\end{pmatrix},\qquad
 Z_2=\begin{pmatrix}0&0\\ X&0\end{pmatrix},\qquad
 Z_3=\begin{pmatrix}0&0\\ Y&0\end{pmatrix},
\end{equation}
and let every remaining $z_i$ act by zero. Every product of two
of these matrices is zero, so the relations of $L_d$ hold.
Define $F(P)=\operatorname{diag}(P,P)$ on morphisms.
The intertwining equations for $P$ show that this is
$L_d$-linear. It respects composition and identities, is
$k$-linear and faithful, and is exact because its underlying
vector-space functor is $V\mapsto V\oplus V$.

Let $U'=(W,X',Y')$. Write a general linear map
$H:F(U)\to F(U')$ as
$\left(\begin{smallmatrix}P&Q\\ C&D\end{smallmatrix}\right)$,
with all four blocks in $\Hom_k(V,W)$.
The intertwining equation for $z_1$ gives
\[
 \begin{pmatrix}Q&0\\ D&0\end{pmatrix}
 =\begin{pmatrix}0&0\\ P&Q\end{pmatrix},
\]
so $Q=0$ and $D=P$. The intertwining equations for $z_2,z_3$ are then
equivalent to $PX=X'P$ and $PY=Y'P$.
We have proved the exact description
\begin{equation}\label{eq:hom-matrices}
 \Hom_{L_d}(F(U),F(U'))
 =\left\{\begin{pmatrix}P&0\\ C&P\end{pmatrix}
   \ \middle|\ P\in\Hom_R(U,U'),\ C\in\Hom_k(V,W)\right\}.
\end{equation}

Let $J=J(L_d)$. The matrices in \eqref{eq:local-action} give
\begin{equation}\label{eq:rad-soc}
 JF(U)=0\oplus V=\soc F(U).
\end{equation}
Indeed, all radical images lie in the second summand, and
$Z_1$ maps the first summand onto it. A vector is annihilated
by $J$ exactly when its first component is zero, again by
$Z_1$. For this local algebra, the submodule annihilated by
$J$ is the socle: it is a direct sum of copies of $S$, and
every simple submodule is annihilated by $J$.

Any homomorphism factoring through an object of $\add(S)$
kills $JF(U)$ and has image in $\soc F(U')$.
By \eqref{eq:rad-soc} it has the form
\begin{equation}\label{eq:control-matrix}
 H_C=\begin{pmatrix}0&0\\ C&0\end{pmatrix}.
\end{equation}
Conversely every $H_C$ factors through the quotient
$F(U)/JF(U)$, followed by the map induced by $C$ into
$\soc F(U')$. The quotient is a finite direct sum of copies
of $S$. Thus the maps \eqref{eq:control-matrix} are precisely
$[\add(S)](F(U),F(U'))$. Equation~\eqref{eq:hom-matrices}
now gives the direct sum in \eqref{eq:controlled}.

For any return map $G:F(U')\to F(U)$,
Equation~\eqref{eq:hom-matrices} shows that $GH_C$ has only
a lower-left block. Hence $(GH_C)^2=0$ and
\[
 (1_{F(U)}-GH_C)^{-1}=1_{F(U)}+GH_C.
\]
By \eqref{eq:radical-definition}, this proves
$H_C\in\rad_{L_d}(F(U),F(U'))$.
Both conditions of Definition~\ref{def:controlled} hold.

We also verify directly that $F$ is a representation
embedding in the ordinary sense. A nonzero module is indecomposable
exactly when its endomorphism ring has no idempotents other
than zero and the identity: an idempotent $p$ splits a module
as $\im(p)\oplus\ker(p)$, and a direct-sum decomposition
gives a projection idempotent.
Suppose $U$ is nonzero and indecomposable and
$H=\left(\begin{smallmatrix}P&0\\ C&P\end{smallmatrix}\right)$
is an idempotent endomorphism of $F(U)$. Then
\[
 P^2=P,\qquad CP+PC=C.
\]
The first equation gives $P=0$ or $P=I_V$.
For $P=0$ the second gives $C=0$; for $P=I_V$ it gives
$2C=C$, which also gives $C=0$ in every characteristic.
Thus $F(U)$ is indecomposable.
Finally, write an isomorphism and its inverse in the form
\eqref{eq:hom-matrices}, with diagonal blocks $P$ and $P'$.
Their products give $P'P=I_V$ and $PP'=I_W$.
Both blocks are $R$-linear, so $P$ is an $R$-linear
isomorphism $U\to U'$. Thus $F$ reflects isomorphism classes.
Consequently $L_d$ is also wild in the sense of
Definition~\ref{def:wild}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The algebra $A_m$ has two vertex basis vectors and $m$ arrow
basis vectors, so its dimension is $m+2$.
Proposition~\ref{prop:strict} proves strict wildness.
Proposition~\ref{prop:family} gives the flat degeneration,
and the end of Section~\ref{sec:family} proves basicness
and connectedness. Since $m+2\geq 5$,
Proposition~\ref{prop:controlled} applies to the special
fibre and proves the remaining assertions.
\end{proof}

\begin{corollary}\label{cor:atlas}
The monotonicity assertion for the representation-type
hierarchy displayed with Conjecture~15.48 in
\cite{SchroerAtlas2023} is false.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:main} gives
$L_5\in\overline{\mathcal O_{A_3}}$, where $A_3$ is
strictly wild and $L_5$ is controlled wild and not strictly
wild. Both algebras have dimension five.
This contradicts \eqref{eq:claimed-implication}, the
strict-wildness step of the displayed hierarchy.
\end{proof}

\section{The classical contraction}\label{sec:contraction}

The following construction gives the local degeneration
underlying Gabriel's closed-orbit result
\cite{Gabriel1975}; see also
\cite[Proposition~15.41]{SchroerAtlas2023}.

\begin{proposition}\label{prop:contraction}
Let $d\geq 1$. Every $d$-dimensional unital $k$-algebra $A$ has $L_d$ as
a degeneration through a $k[t]$-algebra that is free of rank $d$
as a $k[t]$-module and has fixed identity.
\end{proposition}

\begin{proof}
Choose a vector-space complement $W$ to $k1_A$ in $A$.
For $u,v\in W$, write their product uniquely as
\[
 uv=\alpha(u,v)1_A+\beta(u,v),
\]
where $\alpha:W\times W\to k$ and
$\beta:W\times W\to W$ are bilinear.
On the free module
$k[t]1_A\oplus(k[t]\otimes_k W)$ define a bilinear product
by keeping $1_A$ as identity and setting
\begin{equation}\label{eq:general-contraction}
 u*_t v=t^2\alpha(u,v)1_A+t\beta(u,v).
\end{equation}

After inverting $t$, define $g_t$ from the algebra with
product $*_t$ to $k[t,t^{-1}]\otimes_k A$ by fixing $1_A$
and multiplying every vector in $W$ by $t$.
The product in the codomain is induced by the original
product of $A$. Then
\[
 g_t(u*_t v)
  =t^2\alpha(u,v)1_A+t^2\beta(u,v)
  =g_t(u)g_t(v).
\]
The same equality holds if one factor is $1_A$, hence
for arbitrary factors by bilinearity. The map is
invertible over $k[t,t^{-1}]$, so the product is
associative after localization. Each associator lies
in a free $k[t]$-module, whose map to its localization
is injective. It therefore already vanishes over
$k[t]$. This proves associativity of
\eqref{eq:general-contraction}.

The fibre at each nonzero $c\in k$ is isomorphic to $A$
by the specialization of $g_t$. At $t=0$ the product
of any two elements of $W$ is zero, so the special
fibre is $L_d$. The structure constants are polynomials
in $t$, and the dense-open argument in the proof of
Proposition~\ref{prop:family} places $L_d$ in
$\overline{\mathcal O_A}$. Freeness gives flatness.
\end{proof}

\begin{corollary}\label{cor:all-strict}
Every finite-dimensional strictly wild $k$-algebra has
a local degeneration that is not strictly wild.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:contraction} and
Lemma~\ref{lem:local}.
\end{proof}

\endgroup

\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}